\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=26mm,top=21mm,bottom=21mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\providecommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cB}{\mathcal B}

\title[The quantitative Kurosh conjecture]{The quantitative Kurosh conjecture for growth classes}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\hypersetup{pdftitle={The quantitative Kurosh conjecture for growth classes},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
Every growth function of an infinite-dimensional finitely generated associative algebra of superlinear growth is realized by a two-generated graded nil algebra over each countable field. Only a constant dilation of the argument is needed in each direction. Over an arbitrary field the same conclusion holds up to growth equivalence whenever the growth is not bounded above by a quadratic. Every square matrix over each example is nilpotent, and in the arbitrary-field construction this persists under every commutative scalar extension. This proves Zelmanov's quantitative Kurosh conjecture for growth classes, and leaves only the quadratic class for the stronger assertion over every prescribed field. At each prime all these growth classes occur for the logarithms of lower central indices of finitely generated residually finite $p$-groups with property \textup{(T)}. The construction adds finite languages on successively longer tensors and counts the dimension added by each new word, including all its factors.
\end{abstract}
\maketitle
\tableofcontents
\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.30\linewidth}YL{.15\linewidth}@{}}
\rowhead
Any countable field & All nonlinear growth classes, with just dilation in the argument & \link{main}{Thm.}\\
Any field, unbounded ratio to $n^2$ & All such classes and nilpotence of matrices after scalar extension & \link{main}{Thm.}\\
Arbitrary oscillations & One dimension count for the entire family of finite languages & \link{budget}{Prop.}\\
Lie algebras & The same growth classes with nilpotent adjoints & \link{lie}{Cor.}\\
Every prime & All classes for logarithms of lower central and mod-$p$ dimension subgroup indices & \link{group}{Thm.}\\
\bottomrule\end{tabularx}}

\section{The conjecture}
For a finitely generated algebra $A$ over a field $K$, with finite-dimensional generating space $V$, use
\[
                H(n)=1+\dim_K(V+V^2+\cdots+V^n).
\]
The convention for the unit affects at most one dimension. A nil algebra is an associative algebra in which every element has a zero power. We give our examples without a unit. For increasing functions write $f\preceq g$ if $f(n)\le Cg(Dn)$ for constants $C,D\ge1$, with $D$ integral. Mutual domination is growth equivalence, written $f\sim g$. We say explicitly when one may take $C=1$ in both directions.

Zelmanov's conjecture as stated in Greenfeld \cite[Conjecture 1.1 and Section 2]{G} asks whether, apart from linear growth, the growth classes of algebras and nil algebras coincide. We consider infinite-dimensional algebras. Finite dimensions are realized by truncated polynomials without constant term.

\begin{theorem}\label{main}
Let $F$ be the growth function of any infinite-dimensional finitely generated associative algebra of superlinear growth, over any field.
\begin{enumerate}
\item Over every countable field $K$ there exists a positively graded algebra $A$ on two generators of degree one such that every $\Mat_d(A)$ is nil and
\[
               F(n)\le H(Dn),\qquad H(n)\le F(Dn)
\]
for some positive integer $D$. Here $H(n)=1+\sum_{r=1}^n\dim_K A_r$. The matrix assertion holds also over algebraic extensions.
\item If $\limsup F(n)/n^2=\infty$, over every field $K$ there exists such a two-generated graded algebra with $H\sim F$. Every matrix over $A\otimes_K R$ is nilpotent for every commutative $K$-algebra $R$.
\end{enumerate}
\end{theorem}

Part 1 already realizes every class in the conjecture over a single field, for example $\mathbb Q$. Part 2 allows returns to quadratic size along an infinite sequence. By the lower gap bound recalled below, the only class that remains for a prescribed uncountable field is quadratic growth. The results concern finite generation. For finite presentations and different growth bounds see \cite{FP}.

\paragraph{Earlier results.}
Bell and Zelmanov \cite{BZ} characterized growth functions by inequalities on their first differences and used binary words with a lower bound on the gaps between occurrences of a distinguished letter. Greenfeld and Zelmanov \cite{GZ} used matrix wreath products for nil algebras. Greenfeld \cite[Theorem 1.2]{G} realizes an arbitrary nonlinear algebra growth function within a polynomial factor over countable fields and within a factor $n^{\omega(n)}$ for arbitrarily slowly divergent $\omega$ over arbitrary fields. Zheng \cite{Z} constructs two-generated nil algebras of Gelfand--Kirillov dimension two over every field with any prescribed divergent upper factor over quadratic growth. Our earlier paper \cite{Q} obtains quadratic growth over countable fields and matches both bounds for $n^2\lambda(n)$ with $\lambda$ unbounded, nondecreasing and doubling.

Here we use the two moving positions of \cite{Q} and the alternating identities used in \cite{Z,Q}. The additional problem is to handle a function whose value can increase sharply and then grow very little for a long time. Rescaling a separate construction for every interval of lengths can count the same dimension budget repeatedly. We maintain a single sum of the dimensions added in the quotient dual. At a length where the minimum gap increases, we fill the remaining budget one word at a time. At lengths between these increases we use the first-difference inequality of \cite{BZ}. The cost of one new word is bounded independently of the number of blocks it contains.

Figure~\ref{cost} illustrates why the dimension cost of a word can be bounded independently of its length. We insert a word only after both shorter words in the figure have been included.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.26cm,y=.92cm,font=\small]
\foreach \j in {0,...,7}{
\draw[ink,fill=ink!4] (\j,0) rectangle (\j+1,1);
\node at (\j+.5,.5){$W_{\the\numexpr\j+1\relax}$};}
\fill[sea!17] (0,0) rectangle (1,1);
\fill[sea!17] (7,0) rectangle (8,1);
\foreach \j in {0,7}{\draw[sea] (\j,0) rectangle (\j+1,1);
\node[sea] at (\j+.5,.5){$W_{\the\numexpr\j+1\relax}$};}
\draw[thick,copper] (.32,-.2)--(.32,1.35) (7.65,-.2)--(7.65,1.35);
\draw[copper,|-|] (.32,1.32)--(7.65,1.32) node[above,midway]{possible new factor};
\draw[sea,|-|] (0,-.45)--(7,-.45) node[below,midway]{prefix already present};
\draw[ink,|-|] (1,-1.23)--(8,-1.23) node[below,midway]{suffix already present};
\end{tikzpicture}
\caption{At level $i$ each $W_j$ is one of two tensors $U_i,V_i$ of length $L_i$. A factor that adds a dimension must have its cuts in the two shaded blocks. The resulting sum of rank products is bounded by $3L_i^2$ for every word length by \eqref{one}.}
\label{cost}
\end{figure}
\section{Growth data and tensor factors}\label{pre}
We may work with integer data
\begin{equation}\label{f}
 F(n)=1+\sum_{s=1}^n f(s),\qquad
 f(n)\ge n+1,\qquad f(m)\le f(n)^2\quad(n\le m\le2n).
\end{equation}
Indeed \cite[Theorem 1.1]{BZ} gives such a representative using only dilation of the argument. Bounded changes of the initial term are immaterial here and are absorbed by the lower bound on the differences. The ratio condition in part 2 is invariant under growth equivalence. Iteration gives
\begin{equation}\label{iterate}
             f(m)\le f(t)^{2m/t}\qquad (m\ge t\ge1).
\end{equation}
Either $\log F(n)=o(n)$ or the function is equivalent, even by dilation, to an exponential. To see this, \eqref{iterate} with $t=1$ gives an exponential upper bound. If $F(n)\ge e^{cn}$ along a sequence tending to infinity, some $m\le n$ has $f(m)\ge e^{cn/2}$ for all large indices in this sequence. Taking $m\ge t$ proves $\log f(t)\ge ct/4$. The exponential case is included below.

Let $E$ be a vector space with basis the two binary letters. For a family of tensors of various lengths, write $G_n$ for the span of all contiguous length-$n$ factors. A factor is the result of contracting everything outside the chosen interval against arbitrary functionals on the left and right. It suffices to use coordinate functionals. Further contractions give shorter factors. Consequently
\[
           I=\bigoplus_{n\ge1}G_n^\perp\ \triangleleft\
                 T_+(E^*),\qquad
           A=T_+(E^*)/I,\qquad \dim A_n=\dim G_n ,
\]
where $T_+$ is the tensor algebra in positive degrees. Multiplying a relation on either side just adds positions to contract first. We will use families of unbounded lengths, giving infinite dimension.

For two matrices $M_0,M_1$ of size $d$ put
\[
           M(T)=\sum_{w\in\{0,1\}^n}T_w M_{w_1}\cdots M_{w_n}.
\]
This evaluation is multiplicative on tensor products, written as concatenations.

\begin{lemma}\label{test}
Suppose that for every such test over $R[z]$, with $R$ a commutative $K$-algebra, one has $M(G_n)=0$ for all sufficiently large $n$ depending on the test. Then every finite square matrix over $A\otimes_K R$ is nilpotent.
\end{lemma}
\begin{proof}
Write the matrix $X$ as a finite sum $\sum_w C_w [w]$ over nonempty dual words. For each $w$ put a separate path labelled by $w$ from a base vertex to itself, using disjoint interior vertices. Weight the first edge by $zC_w$ and all other edges by identity matrices. For each letter use the block adjacency matrix of its edges. In the base-to-base block of $M(T)$ the coefficient of $z^j$ is the pairing of $T$ with the part of $X^j$ of degree $n$. This vanishes on $G_n$ in all large degrees. Since $X^j$ has no component below degree $j$, it vanishes for large $j$. The variable is needed to distinguish products with different numbers of factors.
\end{proof}

\paragraph{Cut ranks.}
Let $r_U(a)$ be the matrix rank of a tensor $U$ across its cut after $a$ sites, including end ranks one for a nonzero tensor. The space of factors between two cuts $a,b$ has dimension at most $r_U(a)r_U(b)$, by taking bases for the left and right contractions. If the cuts are in separate tensors of a product, use the corresponding ranks of the two tensors. All complete intervening tensors remain fixed.

\section{Pairs of tensors with a prescribed test}\label{pairs}
We construct, for $i=0,1,\ldots$, a pair of tensors $U_i,V_i$ of length $L_i$, with disjoint coordinate supports. Start with the basis words $U_0=00$ and $V_0=11$ at $L_0=2$. At a step from $i$ to $i+1$ choose $B=L_{i+1}/L_i$ a sufficiently large multiple of four. Each new tensor consists of $B$ slots of length $L_i$, numbered from one. Outside a specified interval of slots use $U_i$, with one exception. At slot $B/2$ use $U_i$ for $U_{i+1}$ and $V_i$ for $V_{i+1}$. This distinguishes the outputs. We place a nonzero tensor killing a test inside slots $2,\ldots,B/4$. All restrictions on $B$ below are lower bounds in addition to divisibility by four.

At a fixed alignment the $2^k$ products of $k$ choices from $U_i,V_i$ have disjoint supports. We need no way to recognize the alignment from inside a word.

\subsection*{Countable fields}
Enumerate all pairs of square matrices over $K[z]$, of every finite size. For the test at step $i$ let $d$ be the size and $q$ an upper bound on the degrees of its entries. Write $L=L_i$ and abbreviate $U_i,V_i$ to $U,V$. Choose $m\ge2$ with
\[
                         m^2>d^2(4mLq+1).
\]
On $4m$ consecutive slots starting at slot two use a linear combination of the products $W_{ab}$ with $V$ in slots $a,b$ relative to the beginning of this interval, numbered from zero, and $U$ elsewhere. Use
\[
                    m\le a<2m,\qquad 3m\le b<4m .
\]
The $m^2$ products have disjoint supports and their evaluations lie in a space over $K$ of dimension at most $d^2(4mLq+1)$. Hence there is a nonzero combination $T_i$ with $M(T_i)=0$. Choose $B>128(m+1)$, with
\begin{equation}\label{countB}
                       (4m+2)m^4/B\le 2^{-i-1}.
\end{equation}

\subsection*{Arbitrary fields}
At step $i$ put $d=i+1$, $m=d^2+1$, $v=\lceil\log_2 m\rceil$, and $a_i=mv$. Choose $m$ distinct strings $W_1,\ldots,W_m$ of length $v$ in $U_i,V_i$. Beginning at slot two use
\[
       T_i=\sum_{\pi\in S_m}\operatorname{sgn}(\pi)
                    W_{\pi(1)}\cdots W_{\pi(m)} .
\]
The summands have disjoint supports. In every test of size at most $d$ over any commutative coefficient algebra the alternating matrix product vanishes. Expand in matrix units and pair the permutations interchanging identical units. This works also in characteristic two. Require $B>128(a_i+1)$ and
\begin{equation}\label{allB}
                    (a_i+2)(m!)^2/B\le 2^{-i-1}.
\end{equation}

\begin{lemma}\label{average}
For $0\le a<L_i$ let $r_i(a)$ be the maximum cut rank of the two choices. Extend it periodically. Then
\[
        Q_i=\frac{1}{L_i}\sum_{0\le a<L_i} r_i(a)^2\le e,\qquad
        \sum_{0\le a<L_i}r_i(a)r_i(a+n)\le e L_i .
\]
\end{lemma}
\begin{proof}
The initial ranks are one. Outside the interval for $T_i$, each cut costs at most the corresponding lower rank, since $T_i$ is entirely on one side. Within that interval the factor is at most $m^2$ or $m!$ by expansion. Thus \eqref{countB} and \eqref{allB} give $Q_{i+1}\le(1+2^{-i-1})Q_i$. Take the product, then use Cauchy--Schwarz.
\end{proof}

\paragraph{Finite use of each alphabet of blocks.}
At level $i$ we will include only products of at most $h_i$ blocks $U_i,V_i$. The integers $h_i$ can be arbitrarily large but are finite. In every such construction, each fixed test vanishes on all sufficiently long factors. Indeed after its assigned step, every higher product expands in consecutive blocks of level $i+1$. A factor of length at least $2L_{i+1}$ contains an entire such block. Its evaluation vanishes even after exterior contractions, by multiplicativity in each term. The finitely many earlier levels contribute no factors beyond their maximum lengths. Lemma~\ref{test} gives nilpotence of individual matrices over $K$ in the countable construction and over every commutative extension in the other. Over an algebraic extension in the first case, a finite matrix uses coefficients in a finite extension, so the regular representation reduces the question to a larger matrix over $K$.

\paragraph{Exponential growth.}
Here use the arbitrary-field identities but keep a whole finite family of independent tensors at each step. Start with $00,11$. Form the identity on two members, and on the other $B-a_i$ slots permit independent choices from the whole previous family. All resulting tensors have disjoint supports. If the family sizes are $q_i$, then
\[
                 \frac{\log q_{i+1}}{L_{i+1}}=
                 (1-a_i/B)\frac{\log q_i}{L_i}.
\]
Choose $a_i/B\le2^{-i-2}$. The family of all these tensors and their factors gives the same eventual test vanishing, since whole higher blocks still occur. The displayed ratios are bounded below by a positive constant. In a graded algebra generated in degree one the degree dimensions are submultiplicative. If some fixed degree $n$ had $\log\dim A_n$ less than $n$ times that constant, division of $L_i$ by $n$ with bounded remainder would give a contradiction. This proves exponential growth. Henceforth take $\log F(n)=o(n)$.

\section{The dimensions needed before adding words}\label{base}
Write $x,y$ for choices of $U_i,V_i$ at level $i$. At every level start with all products of at most $h_i$ blocks in which $y$ occurs at most once. Include their factors at every length. Denote the resulting spaces by $\cB_n$, and put $H_{\cB}(n)=1+\sum_{r=1}^n\dim\cB_r$. We require
\begin{equation}\label{separate}
               h_i\ge 1,\qquad L_{i+2}> h_i L_i .
\end{equation}
Thus the products can have an arbitrarily large finite prescribed length bound once we have chosen $L_{i+1}$, before choosing $L_{i+2}$.

\begin{lemma}\label{basebound}
For the countable-field construction $H_{\cB}(n)=O(n^2)$. For the arbitrary-field construction one can choose the lengths with $H_{\cB}(n)=O(F(n))$ provided $\limsup F(n)/n^2=\infty$. In both constructions $\dim\cB_n\ge n+1$.
\end{lemma}
\begin{proof}
The lower bound follows from the normal words in an infinite graded nil algebra. In each degree use words which are not leading words of relations in lexicographic order. These form a basis and are closed under factors. There is an infinite sequence all of whose prefixes are normal, by finite branching. Eventual periodicity would give a nonempty word with all powers normal. Thus the numbers of distinct factors of successive lengths of the sequence strictly increase, since equality would force a unique next letter and then eventual periodicity. Apply this to the algebra dual to the spaces $\cB_n$, which is nil by Lemma~\ref{test} and the finite use of each level.

For an upper bound take $L_i\le n<L_{i+1}$. Only levels $i-1,i$ and higher can contribute by \eqref{separate}. At a level $j=i-1,i$ fix an offset $a$ modulo $L_j$. There are at most $1+n/L_j$ possible complete middles, up to adding a constant for endpoints, since at most one slot is $V_j$. The two partial ends cost at most $4r_j(a)r_j(a+n)$ choices, including their types. Summing over offsets by Lemma~\ref{average} gives $O(n)$.

Every contribution from a higher level is spanned by factors in one or two consecutive members of the pair at $i+1$. For $n\ge L_{i+1}/8$ sum over offsets at level $i+1$ and at most four choices of types. The rank bound gives $O(L_{i+1})=O(n)$. For smaller $n$, fix the offset modulo $L=L_i$ and let $s\le n/L$ be the number of whole slots covered. Fix the types of the partial ends as well. In this length range the interval can meet at most one test region or one isolated distinguishing slot. All other slots are filled with $U_i$.

In the countable construction the complete middles with at most one $V_i$ span at most $s+1$ dimensions. In the remaining terms both occurrences are in the middle and $s\ge m$. For each alignment of the middle against the $4m$ test slots, the exterior of those terms is fixed. They therefore contribute at most one prescribed sum for that alignment even after arbitrary exterior contractions. There are at most $s+4m+1$ such alignments. This gives $O(s+1)$ dimensions for the complete middle. Summation with the two end ranks again gives $O(n)$.

In the arbitrary-field construction a wholly contained test gives just one tensor for each alignment, with $O(s+1)$ such alignments. A test region partly meeting the complete middle has at most $2(a_i+1)$ alignments because one of the two ends cuts it. For each of these expand the at most $m!$ terms. The isolated slot and the constant background cost $O(s+1)$. Thus with $b_i=(a_i+2)m!$ we obtain, throughout $L_i\le n<L_{i+1}$,
\begin{equation}\label{extra}
                       \dim\cB_n\le C(n+b_i L_i).
\end{equation}
The constant is independent of $i$. The extra term is absorbed by $n$ after $b_i L_i$. Before that point its total cost is at most $C b_i^2 L_i^2$.

For $i\ge1$ select $L_i$ sufficiently large, subject to all preceding lower bounds, so that
\[
         F(L_i)\ge b_i^2 L_i^2,\qquad F(L_i)\ge 2F(L_{i-1}).
\]
The $b_i$ are known before choosing any lengths. Taking the next multiple of $4L_{i-1}$ above an arbitrarily large point where $F(n)/n^2$ exceeds $4b_i^2$ suffices. The costs through level $i$ sum to $O(F(L_i))$. The initial level costs a fixed constant in addition to $O(n^2)$. This proves the claimed upper bound even if $F(n)/n^2$ has finite lower limit.
\end{proof}

\section{Adding finite languages}\label{add}
For $d\ge1$ write $\cT(d,k)$ for the binary words of length $k$ in which successive $y$'s are separated by at least $d$ copies of $x$. Write $T(d,k)$ for the cardinality. These are the languages used in \cite[Section 3]{BZ}. We will need only two estimates. For $2\le d\le p$ and $k\ge3p$,
\begin{equation}\label{gap}
           T(d,k)\ge T(d-1,p)^{\lfloor k/(3p)\rfloor},
           \qquad T(d-1,p)\ge p+1 .
\end{equation}
In a word of length $p$ replace $x$ by $xx$ and $y$ by $yx$, then append $p$ copies of $x$. Arbitrary concatenations of these fixed-length words obey the new spacing. Pad the end with $x$'s. The second estimate counts words with at most one $y$.

\paragraph{The cost of a new word.}
Suppose that all factors of the two products obtained by deleting the first or last block of a product of $k$ blocks are already in the chosen spaces. Only intervals meeting both the first and last blocks can add dimensions. Each such interval has length between $(k-2)L_i+2$ and $kL_i$. Summing the ranks over both cuts shows that the total dimension it is possible to add, over all degrees, is at most
\begin{equation}\label{one}
      \left(\sum_{a=0}^{L_i-1} r_i(a)\right)^2\le 3L_i^2
\end{equation}
by Lemma~\ref{average}. Here the right cut can include the final endpoint, whose rank is one. This bound is independent of $k$.

\paragraph{A single cumulative count.}
Set $s_i=4L_i^2+4$. Assume $h_i>s_i$. At level $i$ start with gap $d_{i,s_i}=s_i$. All required words up to this length are in the initial family. For $s_i<k\le h_i$ process the pair $(i,k)$ at integer time
\[
                    t=t(i,k)=kL_i+L_i/2 .
\]
These times are distinct. A higher level has times divisible by $L_i$, unlike those of level $i$. Only finitely many times occur below any bound.

Begin with the spaces $\cB_n$ at every length. Write $S$ for the sum over all degrees of the dimensions added to those spaces to date. At a finite time it is finite, since we have added only finitely many tensors and their factors. At step $(i,k)$ let $d$ be the smallest integer at least $d_{i,k-1}$ such that adding all of $\cT(d,k)$ and their factors keeps $S\le F(t)$. Each word denotes its product of level-$i$ blocks. Taking $d=k$ works by the initial family. Set $d_{i,k}=d$ and make this addition.

If the gap increased, consider also the omitted words of $\cT(d-1,k)$, one at a time in any fixed order. Add them with all factors until the first addition that would exceed $F(t)$, and stop at that word. Such a word exists by minimality of $d$. Future steps require only the full family $\cT(d,k)$. Every word considered at this step has its prefix and suffix of length $k-1$ in the preceding full family, so \eqref{one} applies to every addition. The decision to add a word uses its increment in the span of all levels, which need not equal the dimension of its own factor space.

Write $S(t)$ for the resulting sum at integer time $t$, keeping it constant between steps. At an increase of the gap at level $i$ and block length $p$, set $u=t(i,p)$ and $V=T(d_{i,p}-1,p)$. We have
\begin{equation}\label{jump}
 F(u)-S(u)\le 3L_i^2,\qquad
 f(u)\le 3L_i^2 V\le V^2 .
\end{equation}
The first estimate follows from the first rejected word. For the second, the full family with gap one smaller would exceed the budget, starting from $S(u-1)\le F(u-1)$. Its total additional cost is at most $3L_i^2 V$. Also $V\ge p+1\ge3L_i^2$.

\begin{proposition}\label{budget}
The lengths and finite limits $h_i$ can be chosen so that the resulting algebra satisfies
\[
             F(n)\le H(256n),\qquad
             H(n)\le H_{\cB}(n)+F(4n)
\]
for all sufficiently large $n$.
\end{proposition}
\begin{proof}
Each new dimension in degree at most $n$ comes from a step with $(k-2)L_i+2\le n$. Since $k>s_i$, its time is at most $4n$. This proves the upper bound. In the other direction, all $S(t)$ dimensions counted by time $t$ are present in degrees at most $t$, in addition to the initial spaces.

Fix $i$, write $L=L_i$, and take $n\ge(s_i+1)L$. Suppose the level runs through
\[
                         k=\lceil 128 n/L\rceil .
\]
If an increase of its gap occurs at a time $u$ between $n$ and $t(i,k)$, then $S(u)\ge F(n)-3L^2$. The initial spaces through degree $256n$ more than cover $3L^2$ by Lemma~\ref{basebound}. This proves the lower bound in that case.

Otherwise take the last increase at this level before $n$, if one exists, and use the notation $p,u,V$ of \eqref{jump}. The gap is unchanged from that increase through $k$. By \eqref{iterate} and \eqref{jump},
\[
 F(n)-F(u)\le n V^{4n/u}.
\]
All $T(d_{i,p},k)$ products are present in degree $kL$ and independent by disjoint supports at this fixed alignment. By \eqref{gap} their number is at least
\[
                    V^{\lfloor k/(3p)\rfloor}\ge n V^{4n/u}.
\]
Indeed $x=n/(pL)\ge1$, $4n/u\le4x$ and $\lfloor k/(3p)\rfloor\ge 41x$. Also $n=x pL\le x V^2\le V^{3x}$. This degree is higher than $u$, so we can add the earlier dimensions $S(u)+H_{\cB}(u)\ge F(u)$. This proves the lower bound.

If the gap has never increased, all of $\cT(s_i,k)$ occurs. Choices between $x$ and $y$ at every $(s_i+1)$st position give at least $2^{\lfloor k/(s_i+1)\rfloor}$ products. For fixed $L_i$ this exceeds $F(n)$ for all sufficiently large $n$ by subexponential growth. Thus there is an index $R_i$ depending only on $F,L_i$ such that the lower argument works for every $n\ge R_i$ provided the specified $k$ is reached.

Choose $R_i$ strictly increasing to infinity, with $R_i\ge(s_i+1)L_i$. After choosing $L_{i+1}$ and $R_{i+1}$, take $h_i=\lceil128R_{i+1}/L_i\rceil+1$. At the next step impose $L_{i+2}>h_iL_i$ along with all earlier size requirements. This is possible by the freedom in choosing multiples, including the large-ratio choice in Lemma~\ref{basebound}. All the lengths and finite limits are fixed before starting the dimension count. Every $n\ge R_0$ now belongs to an interval $[R_i,R_{i+1}]$ on which the lower argument applies.
\end{proof}

\section{Consequences}\label{end}
\begin{proof}[Proof of Theorem~\ref{main}]
In the countable case the upper estimate in Proposition~\ref{budget} is at most $F(4n)+O(n^2)$. The lower bound on the differences in \eqref{f} absorbs the last term into $F(Dn)-F(4n)$ for an absolute sufficiently large $D$. Over arbitrary fields with unbounded ratio to $n^2$, Lemma~\ref{basebound} gives $H(n)\le C F(4n)$. The lower estimate is the same in both cases. Finitely many initial inequalities are handled by increasing the dilation because the functions are unbounded. Lemma~\ref{test} and the construction in Section~\ref{pairs} prove the matrix assertions and cover exponential growth as well.
\end{proof}

\begin{corollary}\label{lie}
In every case of Theorem~\ref{main}, the same growth class under $\sim$ occurs for a finitely generated graded Lie algebra over the same field with every adjoint operator nilpotent.
\end{corollary}
\begin{proof}
In $\Mat_3(A)$ take the Lie algebra generated by $E_{ij}a$ for $i\ne j$ and the two generators $a$ of $A$. For distinct $i,j,k$,
$[E_{ij}u,E_{jk}v]=E_{ik}uv$.
Thus each graded dimension lies between six and nine times the associative dimension. If $X^r=0$, then $(\operatorname{ad}X)^{2r-1}=0$ by expanding left minus right multiplication, in all characteristics.
\end{proof}

\section{Lower central indices for all algebra growth classes}\label{allgroups}
For a group $G$ write $\gamma_1G=G$, $\gamma_{n+1}G=[G,\gamma_nG]$ and $D_nG=\prod_{jp^a\ge n}(\gamma_jG)^{p^a}$. These are the lower central series and the mod-$p$ dimension subgroups. The following consequence uses just the countable-field case of Theorem~\ref{main}.

\begin{theorem}\label{group}
For every $F$ in Theorem~\ref{main} and every prime $p$ there is an infinite finitely generated residually finite group $G$ with Kazhdan's property \textup{(T)}, all of whose elements have finite $p$-power order, for which
\[
          \log_p[G:\gamma_nG]\sim F(n)\sim\log_p[G:D_nG] .
\]
Both quotient maps at index parameter $Cn$ separate the whole radius-$n$ ball, for a fixed integer $C$ and a fixed finite generating set. For each $p$ the groups can be taken as quotients of one fixed finitely presented group with property \textup{(T)}.
\end{theorem}

For instance the groups can have both indices of order $\exp(\Theta(n^2))$, and a single quotient of order $\exp(O(n^2))$ separating the ball. There is no assertion of finite presentation of these groups. The estimate is for the indices in two filtrations. Ordinary word growth of the infinite groups is exponential.

\begin{proof}
Use $A$ from Theorem~\ref{main} over $k=\mathbb F_p$, put $R=k\oplus A$, and let
\[
      G=\ker\big(\operatorname{EL}_5(R)\longrightarrow
                                    \operatorname{EL}_5(k)\big),
\]
where $\operatorname{EL}$ denotes the elementary matrix group. Every element of $G$ is $1+X$ with $X$ a nilpotent matrix over $A$. Hence it has $p$-power order. A single root $1+aE_{12}$ already gives infinitely many elements. The group is finitely generated with property \textup{(T)} by \cite{EJ} and finite index. More precisely it is an image of the fixed augmentation kernel of $\operatorname{St}_5(k\langle x,y\rangle)$ over $k$. This follows by lifting elementary words and correcting the constant part by a constant Steinberg element. Indeed the free associative algebra on two letters is finitely presented, so the Steinberg group is finitely presented by \cite[Theorem 3]{KM} and has property \textup{(T)} by \cite[Theorem 6.2]{EJ}. Its augmentation has finite image $\operatorname{St}_5(k)$, since $k$ is finite. The kernel inherits both properties.

Write $h(n)=\dim_k A/A^n=H(n-1)-1$. We compare the lower central indices with the elementary matrix image directly. The subgroups $\gamma_nG$ and $D_nG$ map to the identity in matrices modulo $A^n$, by commutator multiplication and taking $p$-powers. Counting the single root gives the first inequality in
\begin{equation}\label{estimate}
 h(n)\le\log_p[G:D_nG]\le\log_p[G:\gamma_nG]\le a+C_1 h(n).
\end{equation}
For the last inequality take the augmentation kernel $\Gamma$ in $\operatorname{St}_5(R)$. The kernel of truncation to $R/A^n$ is normally generated in the full Steinberg group by roots of $A^n$. They belong to $\gamma_n\Gamma$, since a product of $n$ positive elements in a root is obtained by nested commutators. Normality of $\gamma_n\Gamma$ in the ambient group handles the conjugates. Thus $G/\gamma_nG$ is a quotient of the truncated image $Q$ of $\Gamma$.

The ring $R/A^n$ is local. Its stable rank is one, so rank-five $K_2$ injects into stable $K_2$ by \cite{ST}. Thus the rank-five Steinberg group embeds in the stable group. In the latter, an element of the matrix kernel supported on a finite set of indices centralizes all roots from those indices to a spare index and back. Indeed these two additive groups of roots map faithfully to the corresponding row and column, and conjugation acts by the matrix and its inverse. Their commutators give the roots on the original indices. Enlarging the finite set proves centrality, hence $Q$ has central kernel over its matrix image. The image has order $p^s$ with $s\le25h(n)$. For clarity, if $Q$ is generated by $d$ elements then $|[Q,Q]|\le p^{ds}$. Lift a central element of order $p$ of the image when $s>0$. Its commutators with $Q$ are central of exponent dividing $p$, and generate a subgroup of size at most $p^d$. Killing that subgroup makes the lift central. Induction with the image divided by the chosen central element proves the bound. The abelianization is bounded by that of the fixed presenting group, which is finite by property \textup{(T)}. This proves \eqref{estimate}. All the displayed quotients of $G$ are finite $p$-groups. Since $H(n)\le 1+3h(n)$ for $n\ge2$ by generation in degree one on two letters, \eqref{estimate} gives the desired growth equivalences.

Finally each matrix in a fixed symmetric generating set has entries of bounded degree $d_0$ in $R$. Two distinct elements of the ball of radius $n$ remain distinct modulo $A^{d_0n+1}$. Both filtrations therefore separate that ball at a linear index parameter, proving also residual finiteness.
\end{proof}

\begin{question}
Can one realize quadratic growth by a finitely generated nil algebra over every uncountable field?
\end{question}

\end{document}